%% file: collisions.tex
\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,microtype,xcolor}
\usepackage[unicode,colorlinks,allcolors=blue!40!black,bookmarksnumbered]{hyperref}
\definecolor{colp}{HTML}{17527A}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\hypersetup{pdftitle={Pairwise filtrations and Schur-positive cumulants from collisions of eigenvalues},pdfauthor={}}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\fS}{\mathfrak S}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Frob}{\operatorname{Frob}_q}

\newcommand{\inv}{\operatorname{inv}}

\newcommand{\im}{\operatorname{im}}

\newcommand{\one}{\widehat 1}
\newcommand{\zero}{\widehat 0}

\newcommand{\asc}{\operatorname{asc}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\HH}{\mathsf H}

\newcommand{\by}{\mathbf y}

\newcommand{\spc}{\operatorname{sp}}
\newcommand{\LV}{\mathcal L}
\newcommand{\SV}{\mathcal H}
\newcommand{\NN}{\mathfrak n}

\title{\vspace{-6mm}\textcolor{colp}{Pairwise filtrations and Schur-positive cumulants\\
from collisions of eigenvalues}}
\author{}
\date{}
\begin{document}
\maketitle
\vspace{-16mm}
\begin{abstract}
We reconstruct the LLT polynomial of an arbitrary tuple of skew
diagrams from increasing filtrations attached to the individual
pairs, keeping their embeddings in the induced representations.
When the pairwise products of skew Schur functions are
multiplicity-free, the one- and two-piece LLT polynomials suffice.
This includes tuples of rectangles. A four-box example shows why
the relative positions of subspaces matter in general. Delaying
the filtration steps gives Schur-positive differences after
division by $q-1$, and changes indexed by a forest give positive
mixed differences when all intermediate data are realized.
We realize the corresponding differences of
connected cumulants as the graded characters of joint kernels.
There are two constructions of the pair conditions. One uses
splines on words. The other separates the eigenvalues of blocks
of triangular matrices and divides a restriction map in equivariant
cohomology by an Euler class. The latter applies also to weighted
word sums with strict, weak and disjunctive inequalities.
\end{abstract}
{\small\linespread{.94}\selectfont
\makeatletter
\renewcommand*\l@section{\addvspace{.2em}\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\tableofcontents}
\newpage

\input{collisions/intro}
\input{collisions/slices}
\input{collisions/flags}
\input{collisions/specialize}
\input{collisions/collision}
\input{collisions/pairs}
\input{collisions/poset}
\input{collisions/differences}
\input{collisions/tableaux}
\input{collisions/orders}
\input{collisions/examples}
\input{collisions/tests}
\input{collisions/rectproof}
\input{collisions/end}

%% file: collisions/intro.tex
\section{What do the pairs determine?}\label{s:intro}

Each pair of diagrams contributes to the LLT exponent of a
tableau. Summing over fillings hides which pairs of tableaux
agree on a shared diagram. What information about the pairs
recovers the polynomial of the whole tuple?

For two rows of lengths $a\ge b$ and overlap weight $M$, the
type $(a+b-j,j)$ first appears in degree $\min(M,j)$.
To combine the rows we impose divisibility on that summand by
the corresponding power of a difference of variables. The joint
solution space gives the LLT polynomial after removal of a
polynomial ring factor. For arbitrary diagrams we use subspaces
in place of individual summands.

\subsection{Conventions}

Take an ordered tuple of $k\ge1$ nonempty skew diagrams $D_i$
of sizes $n_i$ and total size $n$. We use French coordinates
with rows numbered from below. A box in column $x$, row $y$
of $D_i$ has content $x-y$ and adjusted content
$x-y+i/(k+1)$. An attack goes from a box to a box of strictly
larger adjusted content at distance less than one. An inversion
is an attack in strict decrease. For a set $I$ of diagrams let
\[
 G_b(I)=\sum_T q^{\sum_{i<j,\ i,j\in I}(\inv_{ij}(T)-b_{ij})}
                       \prod_{i\in I}\prod_{u\in D_i} X_{T(u)} .
\]
Here $T$ runs over fillings on $I$ by positive integers, weakly
increasing to the right and strictly increasing upwards in
each diagram. The attack order is inherited and
$\inv_{ij}$ counts inversions between $D_i$ and $D_j$. The shifts are integers
\[
        0\le b_{ij}\le m_{ij}:=\min_{T\text{ on }\{i,j\}}
                                            \inv_{ij}(T).
\]
Thus $G_0$ is the inversion LLT polynomial and $G_b(\varnothing)=1$.
All statements about symmetric functions hold in every finite
alphabet by specialization, with partitions of excessive length
giving zero. Equality of local data is required as symmetric
functions. It suffices to test in as many variables as there
are boxes on one side. Indeed a filling with distinct letters
exists, so equality forces the same degree. Every monomial of
that degree uses at most that many variables, and symmetry
allows us to move them into the test alphabet.

Color the diagrams by a map $c:[k]\to[r]$, $r\ge1$. For a family
$F(I)$ with $F(\varnothing)=1$ put
\begin{equation}\label{e:cum}
 \kappa_c(F)=(q-1)^{1-r}
      \sum_{\pi\in\Pi_r}(-1)^{|\pi|-1}(|\pi|-1)!
                 \prod_{B\in\pi}F(c^{-1}B).
\end{equation}
Here $\Pi_r$ is the partition lattice, with finer partitions
smaller. Its discrete and one-block elements are $\zero$ and
$\one$, respectively. For $r=1$ this gives $F([k])$. For $r>1$ an unused
color gives zero, by inserting it into the blocks of a fixed
partition of the other colors or as a new singleton.
We use $\N=\{0,1,\ldots\}$ and Schur positivity means coefficients
in $\N[q]$. Characters are Frobenius characteristics over $\C$,
with polynomial degree recorded by $q$.

\subsection{Reconstruction and comparison}

\begin{thm}\label{t:main}
There are representations $U_i$ of $\fS_{n_i}$ with character
$s_{D_i}$, defined on individual diagrams. Each pair $p=\{i,j\}$
with its shift defines an increasing equivariant filtration
$D^p_\bullet$ on $\Ind(U_i\otimes U_j)$ with graded character
$G_b(p)$. These filtrations, with their indicated embeddings,
determine $G_b(I)$ on every subtuple by the polynomial conditions
\eqref{e:concrete}. The same construction gives finite graded
representations of characteristic $\kappa_c(G_b)$.
\end{thm}

Here and below induction from a list of pieces is from the
product of their symmetric groups to the symmetric group on
their union. For the largest shifts each subtuple is normalized
by its own minimum inversion number, by \cite[Lemma 3.1]{Splines}.
Cumulant positivity at those shifts is
\cite[Conjecture 7]{DK}. Our companion paper \cite{Splines}
proves positivity for the whole range of shifts by integral
splines and obtains the higher-order Macdonald theorem.
The new question here concerns the compatibility of the
\emph{embedded} two-piece spaces. The four-box examples in
Section~\ref{s:examples} distinguish two ways in which replacing
them by their characters can lose information.

\begin{cor}\label{c:rect}
Suppose the products $s_{D_i}s_{D_j}$ are multiplicity-free,
i.e.\ all their Schur coefficients are zero or one. The
one- and two-piece polynomials determine every $G_b(I)$
under any matching of the pieces. In particular this holds
for arbitrary tuples of rectangles.
\end{cor}

The rectangle case uses the classical multiplicity-free product
\cite[Theorem 3.1(iv)]{St}. Appendix~\ref{s:rectproof} gives a
direct coefficient calculation. For rows the corollary recovers
Tom's weighted graph theorem \cite[Theorem 2.7]{Tom}. The overlap
and the two-row expansion used above are \cite[(2.9), (2.11)]{Tom}.

Compare two tuples under a matching with equal individual skew
Schur functions. The order and positions of the diagrams and
the allowed shifts may differ. Write $F,F'$ for the two shifted
families. If the pair products are multiplicity-free on one side,
the same holds on the other. Each type occurring at $q=1$ on a
pair then has coefficient a single power of $q$ on either side,
by positivity. Other types have zero coefficient.

\begin{thm}\label{t:comparison}
Under these multiplicity-free hypotheses suppose that, on
every pair and for every occurring type, the exponent for
$F'$ is at least that for $F$. For every subset $I$,
\[
          \frac{F'(I)-F(I)}{q-1}
\]
is Schur positive. If the exponents on pairs within each color
are unchanged, then $\kappa_c(F')-\kappa_c(F)$ is Schur positive.
\end{thm}

Theorem~\ref{t:forest} treats mixed differences. Its proof
identifies their coefficients with multiplicities in the joint
kernel of the maps undoing individual changes. All three results
have versions with multiplicities using actual subspaces.

There are two ways to read the proofs. For LLT polynomials one
may start in Section~\ref{s:bridge}, which supplies the free
modules and inclusions needed in Sections~\ref{s:pairs}--\ref{s:diff}
from \cite{Splines}. The independent construction in
Sections~\ref{s:slices}--\ref{s:collision} applies to affine
conditions on triangular matrices, including the disjunctions
of Section~\ref{s:orders}. It realizes a division of maps by
separating eigenvalues. This step controls every entry of the
restriction matrix, including those invisible on the successive
word quotients. For the scope of the formal proofs see
Section~\ref{s:tests}. The diagram proof in Lean is independent
of geometry. The affine-slice proof in Lean takes the cohomological
data constructed in the text as hypotheses.

%% file: collisions/slices.tex
\section{Affine conditions on triangular matrices}\label{s:slices}

Let $V$ have an ordered basis indexed by $1,\ldots,n$,
partitioned into $k$ nonempty pieces $V_a$ (we also use
$V_a$ for the corresponding subspace). A pair $(i,j)$,
$i<j$, denotes the entry from $i$ to $j$, with matrix
unit $E_{ji}$. Choose a set of \emph{long} pairs $\LV$
closed under enlargement of the interval $[i,j]$. Denote
all other pairs by $\SV$ and call them short. The space
$\NN$ spanned by the long entries is an ideal in the
algebra of lower triangular matrices. Let $U$ be the
lower unitriangular group.

For each $a$ choose a nonempty affine subspace
$S_a\subset\NN\cap\End(V_a)$ and an affine function
$f_a:S_a\to\C$. The choice $f_a=0$ is allowed.
Take the affine space $S\subseteq\NN$ with these
restrictions within pieces and all other long entries
free. We make the following assumption.
\begin{quote}
$S$ is invariant under conjugation by $U$, and the
functions $f_a$ of its respective diagonal blocks are
invariant on $S$ under that conjugation.
\end{quote}
For any $N\in\NN$ and strictly lower triangular $Z$, putting
$M=(1+Z)N(1+Z)^{-1}$ gives
\begin{equation}\label{e:balance}
            M-N=ZN-MZ,\qquad M\in\NN .
\end{equation}
A minimal long entry is unchanged, since terms on the right
involve only strictly smaller intervals. We will also balance
the two products after summing entries of this equation.

The same assumptions hold on leaving out any pieces.
Indeed, extend by arbitrary permitted matrices on those
pieces and take the other entries incident with them zero.

For a word $w$ of positive integers on the vertices, write
$\asc_E(w)$ for the number of strict rises on a set $E$ of
pairs. Let $S_a(w)$ be the affine intersection obtained
by setting to zero all entries from $i$ to $j$ within
that piece with $w_i<w_j$. Call $w$ admissible if for
each $a$ this intersection is nonempty and
$f_a$ vanishes identically on it. For such words put
\begin{align}
 d_a(w)&=\asc_{\binom{V_a}2}(w)+\dim S_a(w)-\dim S_a,
       & h_{ab}(w)&=\asc_{\SV_{ab}}(w),                 \label{e:degree}
\end{align}
where $\SV_{ab}$ contains just the short pairs between
different pieces $a,b$. Here $\binom{V_a}2$ refers to
the basis indices in that piece. The first integer is
nonnegative, since one equation per rise suffices.
We restrict to pieces admitting a word. Otherwise products
for every partition of the whole set vanish, since some factor
contains a piece without a word. Its shifts and any common
normalization for that piece can be set to zero. Subtract the
constant $c_a=\min d_a$ and write
$\bar d_a=d_a-c_a$. The choice of the letter $c_a$
has no relation to the coloring map $c$.

For each $I\ne\varnothing$ define
\begin{equation}\label{e:slice}
 F_b(I)=
  \sum_{w\ {\rm admissible}}
    q^{\sum_{a\in I}\bar d_a(w)+
             \sum_{a,b'\in I,\,a<b'}(h_{ab'}(w)-b_{ab'})}
                             \prod_i X_{w_i}
\end{equation}
on the indicated pieces only. Set $F_b(\varnothing)=1$. For clarity, a minimum
or maximum over words here can equally be taken over
permutations of distinct letters. Break ties in reverse
order of the vertices to preserve all strict rises.
Call a piece \emph{constant} if $\bar d_a=0$ for all
its admissible words.

\begin{thm}\label{t:slices}
The functions in \eqref{e:slice} are symmetric and all
their colored cumulants are Schur positive. Here one may
take $0\le b_{ab'}\le\min h_{ab'}$ for pairs of constant
pieces and zero otherwise. The same holds for every
additional shift allowed by the divisibility test of
Section~\ref{s:pairs}. For constant pieces the reconstruction
and comparison results of Section~\ref{s:intro} hold with
the corresponding one-piece and two-piece functions. The
weighted form in Section~\ref{s:weighted} extends these results
to varying internal degrees. In that case identify the
one-piece spaces with their gradings, and test multiplicity
freeness of each pair product after setting $q=1$.
\end{thm}

Here are two special cases of the rules.
\begin{itemize}
\item Choosing all the spaces unrestricted and $f_a=0$
      counts rises exactly on the short pairs, with no shifts.
      For a single block this is a unicellular LLT polynomial in
      the ascent convention. For the cohomological realizations
      of unicellular LLT polynomials see
      \cite[(1.3)]{MS}, \cite[Corollary 7.9]{PS} and
      \cite[Theorem 5.4]{KL}. Here the maps between different
      block decompositions will also be needed.
\item An equation setting the sum of entries on a nonempty
      set of long pairs to one requires at least one
      weak decrease there. With disjoint supports each
      such equation keeps its rank for every admissible
      word. If $f_a$ is the sum of some other free
      entries, all pairs in its support must be strict
      rises. The internal degree $d_a$ is again the
      number of short rises. The invariance assumption
      is automatic for conditions on minimal long pairs.
      Later we use sums that are invariant only after
      imposing other equations.
\end{itemize}

\subsection{The spaces}

Write $T=(\C^\times)^k$ for the torus scaling the pieces,
and $A=H^*(BT;\C)=\C[y_1,\ldots,y_k]$, with $y_a$
the first Chern class for the $a$th character. Use half
the cohomological degree as polynomial degree throughout.
For $\pi\in\Pi_k$ let $S_\pi$ be the subspace of $S$
on which entries between different blocks of $\pi$ are zero.
For $a\ne b$ let $\LV_{ab}$ be the set of long pairs
joining those pieces. Thus
\[
      s_\pi:=\dim S_\pi=\sum_a\dim S_a+
          \sum_{a<b,\ a\sim_\pi b}|\LV_{ab}|.
\]
Let $X_\pi$ consist of $N\in S_\pi$ and a full flag of
$V$ preserved by $N$ and split over the blocks of $\pi$.
Splitting means that each flag subspace is the sum of
its intersections with the block subspaces. This is a
closed condition, expressed by stability under block
projections. We also use flags of type $\mu$ with
successive dimension increments $\mu_1,\ldots,\mu_l$,
including zero increments. Stability means
$N F_j\subseteq F_j$ for each flag subspace. For instance,
a partial flag with just one step imposes no condition on $N$. The functions
$f_a$ give a map from each such space to $\C^k$. We
will use cohomology at the origin and the maps from
that fiber to nearby ones.

%% file: collisions/flags.tex
\section{Flags and equivariant cohomology}\label{s:flags}

We spell out the action used here since the eigenvalues
will move. We use complex coefficients and the ordering
of eigenlines convention for the Grothendieck--Springer
action. Compare the invariants identity in the nilpotent setting in
\cite[Proposition 3.1]{KT}. We derive the precise version for
stable flags, including nonnilpotent endomorphisms, directly.

\begin{lem}\label{l:shuffle}
Let a complex algebraic variety carry a vector bundle of
rank $n$ and an endomorphism. The derived proper pushforward
of the constant sheaf of its invariant full flags has a natural
$\fS_n$-action. Invariants for
$\fS_\mu=\prod_j\fS_{\mu_j}$ give the pushforward
for flags of type $\mu$. When the bundle is a direct
sum with disjoint spectra, the action on the full flags
is the induction of the actions of the summands, with
components indexed by shuffles.
\end{lem}
\begin{proof}
Consider the simultaneous resolution over $\End(V)$.
It is small, as is its partial flag version. Indeed for
two flags of the same type in one relative position,
the space of endomorphisms preserving both is the Lie
algebra of their common stabilizer. Its dimension plus
the dimension of the orbit of the pair is $n^2$. The Lie algebra contains an element
with distinct eigenvalues, using a basis adapted to the pair. Thus the fiber square off
the regular semisimple locus has dimension less than
$n^2$, since there are finitely many relative positions.
The source is a smooth vector bundle over a flag variety.

By the small map theorem \cite[Remark 4.2.4]{dCM}, the pushforward
shifted by $n^2$ is the intermediate extension of the
local system on the distinct-eigenvalue locus. Ordering
the eigenlines gives the action there, and remembering
them in consecutive packets gives the invariants. Both
statements extend by uniqueness. The same reasoning
works relatively over smooth bases by local triviality.
We then pull back using proper base change, or use the
$\GL(V)$-equivariant construction on the endomorphism
space. In the applications below one can first work
over the endomorphism bundles on the smooth finite
approximations to $BT$, then pull back to any of the
specified families.

To verify induction, first work on the open set of
tuples of block endomorphisms with mutually disjoint
spectra. Each invariant flag splits by the spectral
projections, which are polynomial in the endomorphism
locally on this open set by the relatively prime
characteristic polynomials. Thus we have a disjoint
union indexed by shuffles of the block flags. Each
part comes from the product of the simultaneous
resolutions of the summands. Shifted by the dimension
of this open set, these are again intermediate extensions
by smallness of the product. The two actions agree over
distinct eigenvalues by ordering the eigenlines, hence
on the whole open set. Pull this equality back to the
given family. In particular no intermediate extension property
is needed on the pulled-back, possibly singular base.
\end{proof}

For $X_\pi$ we always use the induced action from its
blocks on the shuffle components, also at equal eigenvalues
in different blocks. This convention is part of the
definition. The full flag components are products
of the flag families of the blocks. On restricting to
$\fS_\mu$-invariants, group the shuffles by the numbers
of letters of each block in each step. The stabilizer
within each packet permutes the letters of the same
block in that packet. Lemma~\ref{l:shuffle} gives precisely
the split flag spaces of type $\mu$. This also works
over the base of the functions $f_a$ and their fibers,
since the action and the invariants statement are
defined on the pushforward to the matrix space.

\subsection{Compact supports}

Write $H^*_{T,c}(X)$ for cohomology with compact
supports in the fibers over $BT$. More explicitly use
\[
   E_m=(\C^{m+1}\setminus 0)^k,\qquad
   B_m=(\mathbb P^m)^k,\qquad E_m\times_T X\to B_m .
\]
Use ordinary compact supports on the total space and
restriction along the closed inclusions of the bases,
then take stable values in each degree. For the spaces
below stability follows directly from a filtration by
complex representations of $T$ (and
short exact sequences of vector spaces in each even degree).
Indeed a linear cell of dimension $b$ gives
$H^{*-2b}(B_m)$ by the Thom isomorphism. Consequently
an equivariant affine paving gives even cohomology
free over $A$ in the stable limit, with a generator
in degree $b$ per cell in the halved grading.
All our cells have linear torus action after translation
by a fixed point.

We will use closed restriction and compactly supported
cohomology in families. At every finite stage our spaces are locally compact
Hausdorff. We use derived base change for proper supports
and the projection formula \cite[Theorems 5.10, 6.3]{SS}.
In particular a stalk of $R^j f_!\C$ computes the $j$th
compactly supported cohomology of the fiber. Cup products from $B_m$,
restriction from stage $m+1$, and the identifications
for partial flags commute with passage to stalks and
the specialization maps below. For instance closed
restriction is induced by the map to the direct image
of the constant sheaf of the closed subspace, followed
by the pushforward with proper supports. A zero section
of a complex vector bundle therefore gives multiplication
by its Euler class under the compactly supported Thom
isomorphism. These claims use no properness of the
map from the matrix space to the parameter space.
Our convention on associated bundles gives Euler class
$y_b-y_a$ to a coordinate from piece $a$ to piece $b$.
All Thom isomorphisms use the complex orientation.

%% file: collisions/specialize.tex
\section{A kernel imposing strict comparisons}\label{s:spec}

Choose positive real numbers $\epsilon_a$ sufficiently
small that no nonzero constant value of $f_a$ on a
nonempty $S_a(w)$ occurs on $[0,\epsilon_a]$. There are
only finitely many rise sets. For $J\subseteq[k]$ let
$X_{\pi,J}$ be the locus in $X_\pi$ given by
\[
            f_a=\epsilon_a\ (a\in J),\qquad
            f_a=0\ (a\notin J).
\]
Use the same notation with a superscript $\mu$ for
partial flags. We define
\begin{equation}\label{e:strict}
 \HH_\pi=\ker\left[
   H^*_{T,c}(X_{\pi,\varnothing})\xrightarrow{\oplus\spc_a}
      \bigoplus_a H^*_{T,c}(X_{\pi,\{a\}})\right].
\end{equation}
The arrows are generization from zero in the indicated
direction. We detail this choice and the kernel.

\subsection{The word calculation}

A word of content $\mu$ determines a coordinate flag
by using at step $j$ all vertices with label at most
$j$. On split flags take the product of lower triangular
Schubert cells in the blocks. Their dimensions count all
rises within blocks of $\pi$. More explicitly there
is a unique lower unitriangular representative $g$ in the
blocks with free entries exactly on the rises within the blocks, and zero
other off-diagonal entries. Indeed the remaining positions
form the stabilizer of the coordinate flag. Multiplication
by the stabilizer on the right gives this representative
uniquely by successively removing entries in increasing
distance from the diagonal. These are equivariant
coordinates for conjugation by $T$.

Conjugating $N$ back by $g$ preserves the affine equations
and $f_a$. At the coordinate flag it must have zero
entries on all rises. The remaining choices are precisely
the $S_a(w)$ and free long entries on the nonrises between
different pieces in the same block. The entire calculation
over the parameter box $\prod_a[0,\epsilon_a]$ is therefore
a product on each word cell. For each $a$ the following cases exhaust the possibilities.
\begin{enumerate}
 \item an empty intersection or a nonzero constant value,
       giving no cell over the box,
 \item the zero function, allowing only parameter zero,
 \item a nonconstant affine function, giving a trivial
       affine family of hyperplanes over the interval.
\end{enumerate}
The last two descriptions follow by ordinary affine
coordinates within a single piece, of torus weight zero.
Thus for a word present at the origin the cell occurs
precisely for $J\subseteq D(w)$, where $D(w)$ indexes
the nonconstant functions. At all these vertices it
has the same dimension, and the parameter maps are
product projections on its allowed face.

Order the ambient Schubert cells so each initial union
is closed, and use its inverse image in every family.
Intersecting the cells with split flags gives precisely the
block coordinates above. Indeed the block components determine
the pivot at each index, and multiplying their representatives
gives the unique ambient representative. We read compactly
supported cohomology starting at the open end of this
filtration, so successive subquotients are the individual cells. The successive differences above give
vector bundle cells over $B_m$ on each allowed face.
On every relatively open face of the box the cohomology
sheaves of the pushforward with proper supports are
locally constant, concentrated in even degrees. Indeed
this holds for the cells, and the exact sequences for
open and closed subspaces are short exact in even
degrees. Extensions of local systems are locally constant
on these faces. Stalks are the compactly supported
cohomology of the fibers, by base change for proper
supports.

For a sheaf constant on each open face of a box, the
map from a face to a larger incident face takes a germ
to its restriction on that face near the given point
and then continues in the face. We include faces with
some coordinates at their upper endpoints by continuing
along positive coordinates, where the same local systems
are defined in a slightly larger box. Continuation is
unique since the open faces are contractible. These
maps compose. In fact a representative section near
a point of the smallest face restricts to the other
faces there, where the two maps agree, and continuation
gives the assertion everywhere. Applying this to the
ordinary cohomology sheaves constructs the maps
$\spc_a$ and the commuting cube for all $J$. They are
natural in the sheaves, in particular for the actions
in Section~\ref{s:flags} and for the exact sequences
of the cell filtration. This construction uses stalks
of cohomology sheaves, without interchanging iterated
nearby cycle functors.

Give the cube the usual cochain differential increasing
$|J|$, with sign $(-1)^{\#\{b\in J:b<a\}}$ on adjoining
$a$. On the graded term of a word present at the origin
it is the constant cube on $D(w)$, zero elsewhere.
If $D(w)\ne\varnothing$ this is contractible by toggling
any one of its indices. If $D(w)=\varnothing$ it
contributes only in degree zero. By the exact sequences
of the filtration the entire cube has no higher cochain
cohomology. At a step with open part $O$,
total space $Y$ and closed part $Z$, one has a short exact
sequence of cubes $0\to C_O\to C_Y\to C_Z\to0$, and hence the
same short exact sequence on kernels since $H^1(C_O)=0$.
The degree zero cohomology of the whole cube, namely
\eqref{e:strict}, has a filtration by exactly the
admissible words, with one free $A$-module per word.
The same holds for every type $\mu$. All statements here
first hold at a finite stage. Passage to the stable limit
is degreewise, and a free rank-one subquotient over $A$
can be lifted homogeneously by lifting its generator.

\begin{prop}\label{p:character}
Use $\HH_\pi$ with the degree of a class in $H^{2j}$
now given by
\[
                        j-s_\pi-\sum_a c_a .
\]
Denote this module by $M_\pi$. It is finite free over
$A$, nonnegatively graded, with graded characteristic
\begin{equation}\label{e:char}
                 \Frob M_\pi=
                 \frac{\prod_{B\in\pi}F_0(B)}{(1-q)^k}.
\end{equation}
\end{prop}
\begin{proof}
The dimension of an admissible word cell is
\[
       s_\pi+\sum_a d_a(w)
                 +\sum_{a<b,\ a\sim_\pi b}h_{ab}(w).
\]
Indeed each long pair between pieces contributes one
dimension, either for the flag or for the matrix, and
a short one contributes just on a rise. For partial
flags the same count gives the Hilbert series of the
$\fS_\mu$-invariants by Lemma~\ref{l:shuffle} and the
split convention. Invariants are exact. The coefficient
of a monomial of content $\mu$ in a Frobenius characteristic
is the dimension of these invariants by duality with
complete symmetric functions. The block factors multiply
because the letters in different blocks can be chosen
independently, also when labels coincide. This proves the
formula and symmetry.
\end{proof}

For later use the module for a split partition is
canonically induced from its block modules. Indeed the
cube on each shuffle is the tensor product of the block
cubes by K\"unneth and the independent parameters.
This works over the separate polynomial rings of the
blocks. There is no need to choose splittings of the
word filtrations that respect the symmetric group.

\subsection{Compatible lifts on the separated space}\label{s:lifts}

We record how to use a single product basis with the word
filtration for all the pairs. On one piece work first
nonequivariantly. For a surviving word take the union of
the Schubert cells whose closures contain its cell. This
union is open, and the chosen cell is closed in it.
Use inverse images in our families. The preceding cube
argument applies both on this union and after removing
the chosen cell from it, by restricting the filtration. In
particular the map on kernels to the class of the chosen
cell is onto. Lift its unit homogeneously there and extend
by zero from the open union. Only cells above the given
one in the closure order are needed. The torus of a single
piece acts trivially, so these lifts give a basis also
over its polynomial ring, with constant action matrices.

On each shuffle of the completely separated space take the
exterior products of these lifts. The shuffle components
are open and closed. Closure comparisons in a product of
block flags imply the corresponding ambient comparisons:
the product cells are contained in the indicated ambient
cells and the block flag embedding is closed. Thus the
lifts are adapted to any common linear extension of the
ambient order. The leading class is the product of the
cell units by the complex orientation.

Any two choices of normalized lifts for the same filtration
differ by a unitriangular matrix. At each surviving step
the lifts have the same projection to the rank-one
quotient, so their difference belongs to the preceding
open part. At the other steps the inclusion on kernels
is an isomorphism. This also allows initially inhomogeneous
lifts. For a graded image with triangular generators,
project each generator to the degree of its leading term. The
resulting columns are still in the graded image, and their
triangular determinant is unchanged. The change of columns
therefore has determinant one and the new columns span
the same image.

%% file: collisions/collision.tex
\section{Separation of spectra and Euler division}\label{s:collision}

For $\sigma\le\pi$ the inclusion of split flags and
block matrices gives a closed inclusion
$i_{\pi\sigma}:X_{\sigma,J}\longrightarrow X_{\pi,J}$
for each $J$. Let $W_{\pi\sigma}$ be the span of the
long entries within blocks of $\pi$ but between different
blocks of $\sigma$. Its equivariant Euler class is
\begin{equation}\label{e:euler}
     e_{\pi\sigma}=\prod_{(i,j)\ {\rm in}\ W_{\pi\sigma}}
                         (y_{a(j)}-y_{a(i)}),
\end{equation}
where $a(i)$ is the piece of vertex $i$. The dimension
is $s_\pi-s_\sigma$. All factors are nonzero. The group acting on a split space
is understood in the sense of Section~\ref{s:flags}.

\begin{thm}\label{t:division}
The restriction $i_{\pi\sigma}^*$ on \eqref{e:strict}
is divisible by $e_{\pi\sigma}$. The maps
\[
         u_{\pi\sigma}=i_{\pi\sigma}^*/e_{\pi\sigma}:
                            M_\pi\longrightarrow M_\sigma
\]
are graded equivariant injections of degree zero,
satisfying composition. On each word quotient of the
filtration they multiply by the product of
$y_{a(j)}-y_{a(i)}$ over the newly separated short
pairs with $w_i<w_j$. In particular they are invertible
after inverting differences between newly separated pieces.
\end{thm}

\subsection{A family with an explicit general fiber}

Choose a diagonal $D$ scalar on each block of $\sigma$,
with distinct values on different blocks. For fixed $J$
take the same matrix parameters as for $X_{\pi,J}$,
now requiring the split flag over $\pi$ to be stable
under
\[
                               tD+N,\quad t\in\C .
\]
There is a constant closed subfamily $X_{\sigma,J}$
given by setting the entries of $W_{\pi\sigma}$ to zero
and requiring the flag to split over $\sigma$. At $t=0$
this gives the required inclusion.

For $t\ne0$ the whole family has a $T$-equivariant
product description
\begin{equation}\label{e:product}
           W_{\pi\sigma}\times X_{\sigma,J}
                             \times\C^\times ,
\end{equation}
with the constant subfamily given by the zero section.
Here is a construction including the possible effects
of changes of basis on the diagonal blocks. Take a fixed
order of the long entries in $W_{\pi\sigma}$ by increasing
distance $j-i$, ordering ties arbitrarily. Conjugate by
$1+xE_{ji}$ to remove each entry in turn. The contribution
from $tD$ at this entry is $tx(D_{ii}-D_{jj})$.
All further changes from the strictly triangular part
have larger distance. Conjugation of $N$ preserves the
permitted affine equations and each $f_a$, and the
additional contribution from $tD$ is in a free direction.
Thus each step is legal, even though later steps can
modify entries within a single block. All operations
are regular for $t\ne0$. Reversing the steps recovers
the initial matrix from the final block matrix and
the parameters $x$. In the reverse construction, just
before undoing a step its entry is still zero since
all previously undone steps have greater distance or
different positions at equal distance. Each parameter
has the weight of its entry.

Apply the same changes of basis to the flags. The final
operator has disjoint spectra on the $\sigma$-blocks
because all remaining matrices are nilpotent. Its
invariant flags therefore split automatically over
$\sigma$, proving \eqref{e:product}. The construction
also works on the matrix bases alone, before introducing
the flags.

\subsection{Restriction through the general fiber}

Form the pushforward with proper supports to the $t$-line
on each finite approximation. The cohomology sheaves are
constant off zero by \eqref{e:product}. Restricting a germ
at zero to the positive ray gives a map from special to
general compactly supported cohomology, just as in
Section~\ref{s:spec}. For the constant closed subfamily
this map is the identity. Naturality of closed restriction
therefore gives a commutative square
\[
\begin{array}{ccc}
 H^*_{T,c}(X_{\pi,J})&
   \xrightarrow{\ \spc\ }&
 H^*_{T,c}(W_{\pi\sigma}\times X_{\sigma,J})\\
 {\scriptstyle i_{\pi\sigma}^*}\downarrow &&\downarrow
                 {\scriptstyle\text{zero section}}\\
 H^*_{T,c}(X_{\sigma,J}) &\xrightarrow{\quad 1\quad}&
 H^*_{T,c}(X_{\sigma,J}) .
\end{array}
\]
Under the Thom isomorphism the right arrow is multiplication
by \eqref{e:euler}. In particular $i_{\pi\sigma}^*$
is divisible on the entire upper left module, before
taking any kernels.

The upper arrow intertwines the induced actions. Indeed
use the endomorphism $tD+N$ over the matrix base, take
the proper flag pushforward blockwise in $\pi$, and
induce from the blocks. This gives an action over the
whole line. On the punctured line the changes of basis
in \eqref{e:product} and Lemma~\ref{l:shuffle} identify
the action with the one from $\sigma$, by transitivity
of induction. In this identification, adding a scalar
$t\lambda$ to an entire block leaves its action unchanged.
Indeed work first over $\End(V_B)\times\A^1$ for that block.
The translation preserves the family of invariant flags
and the ordered eigenlines on the regular semisimple locus.
Uniqueness of intermediate extension therefore gives the identification
over the universal base, and we pull it back.
On the punctured matrix family the complex with its
action is pulled back from the split one along the
vector bundle projection. The compactly supported Thom
isomorphism is natural for this action by the projection
formula. It follows that division gives an intertwiner.
In particular the argument does not require compatibility
of a restriction to split flags with the ordinary
Springer action as a separate assumption.

The undivided restrictions commute with the maps along
the $f_a$ by naturality for their families. Since the
target modules at every $J$ are free over $A$, we may
cancel the same nonzero Euler class on each vertex,
in stable degrees. This proves the assertion about
the kernels. The degree shifts compensate exactly for
the Euler degree. Ordinary restrictions compose and
the sets of removed roots in two consecutive splittings
are disjoint, so cancellation also proves composition. The
identity splitting gives the identity map.

\subsection{The diagonal entries}

For clarity, take the same closed filtration of the
ambient flag variety on both spaces, using the lower
triangular Schubert cells. Its intersection with split
flags is exactly the split cell of the same word.
For example, all prefix ranks of a split flag are the
sums of the corresponding prefix ranks of its blocks.
Taking successive differences determines each pivot
with its block and step. Equivalently the unique echelon
representatives of Section~\ref{s:spec} for split
flags have only block entries.

In each admissible cell the restriction sets to zero
the newly separated flag coordinates on rises and
the newly separated long matrix entries on nonrises.
This follows in the conjugated coordinates, since the
representative for the smaller cell is already split.
The map on cell cohomology is multiplication by the
Euler class of precisely these coordinates. It contains
one factor for every removed long pair and one for
every removed short rise. This also computes the map
on the word quotients of \eqref{e:strict} by the cube
calculation. The restriction preserves the filtration,
and so does its quotient by the Euler class, since all
successive quotients are free. Cancelling now gives the
asserted diagonal entries. They are nonzero and become
units after the indicated localization. There are equally
many admissible words on both sides, since admissibility is
internal to each piece. This proves
Theorem~\ref{t:division}. Notice that computing only
the diagonal would not have proved divisibility of
the off-diagonal entries.

%% file: collisions/pairs.tex
\section{Reconstruction along the pair diagonals}\label{s:pairs}

Use Theorem~\ref{t:division} to regard every $M_\pi$
as a submodule of the completely separated $M_{\zero}$.
In particular, for $p=\{a,b\}$ with $a<b$, let $L_p$
be the submodule obtained when just $a,b$ are in a
common block of size two. Write $\Delta_p=y_b-y_a$.
The difference between this choice and the signs in
\eqref{e:euler} is immaterial for submodules.

\begin{prop}\label{p:pair}
Inside $M_{\zero}$ one has
\begin{equation}\label{e:intersection}
             M_\pi=\bigcap_{p\ {\rm inside}\ \pi} L_p .
\end{equation}
Each $L_p$ is induced from the two-piece module on that
pair and the separated modules on the other pieces,
using the inclusion for the pair alone.
\end{prop}
\begin{proof}
The last assertion follows from the block product
description. The flags are indexed by shuffles, the
restriction in the nontrivial block acts independently
of all other flags, and its Euler factor is the one
on that pair. These identifications use ordinary
induction on ordered sets of flag steps. Concretely
an outer shuffle followed by an inner shuffle specifies
exactly one final shuffle. The identification is the
same for all ways of bracketing the pieces.

The inclusion from left to right follows from composition.
Work in the common vector space over the fraction field.
At the prime $(\Delta_p)$ for an internal pair,
$M_\pi\to L_p$ is an isomorphism after localization,
since all the other differences are units there. At
any other prime of height one not coming from an internal
pair, $M_\pi\to M_{\zero}$ is an isomorphism. These
claims follow from the last assertion of
Theorem~\ref{t:division}. They suffice since a free
module over $A$ is the intersection of its localizations
at height one in its fraction space. Indeed expand in
a basis and check that no irreducible factor can occur
in the denominator of a reduced coordinate.
\end{proof}

\subsection{The allowed divisions}

For the two-piece map on $p$ alone let $\rho_p$ be the
largest integer such that its image is contained in
$\Delta_p^{\rho_p}$ times the separated target. This integer
is finite since the map has full positive rank. Extension by
the other factors and induction preserve the containment.
Moreover,
\begin{equation}\label{e:limit}
                   0\le\rho_p\le\min_w h_{ab}(w).
\end{equation}
Indeed in bases lifted along the two word filtrations,
divisibility must hold in particular on the diagonal.

Here is a finite calculation of $\rho_p$ which also works
for pieces with nonconstant internal degree. On the pair
alone split the torus into the common scalar torus and a ratio
torus, with coordinates $y_a$ and $\Delta_p$ in cohomology.
The common scalar acts trivially on the matrices, flags and
maps. At the level of the Borel construction this gives an
independent classifying space factor, so the entire pair
inclusion is extended from $\C[\Delta_p]$. We use the same
letters for the modules over this smaller ring in the next
calculation.

Here the change of torus coordinates is made in the stable
limit. For clarity, approximate the new coordinates by a
second system $E'_m$ and compare the two through $E_m\times E'_m$
with diagonal torus action. The projection to either Borel
space has the unused approximation as fiber. Pullback
over the base, with compact supports in the original $X$
direction only, is an isomorphism in any fixed degree for
$m$ large. Indeed each unused factor
$\C^{m+1}\setminus0$ has vanishing reduced cohomology
through degree $2m$, so this first holds on the bases by
the cohomology spectral sequence of a fibration, then on each cell by Thom naturality
and on the whole by the filtration. The comparison commutes
with restriction and with the parameter maps by base change.
This justifies the tensor description without requiring an
automorphism of a particular truncated product of projective
spaces.

Choose homogeneous free generators on the source and target of
the unshifted pair inclusion. Index their degrees $t_j$ and
$d_i$ respectively by the admissible permutations of the pair,
so that as lists
\[
              d_i=\bar d_a(w_i)+\bar d_b(w_i),\qquad
              t_j=d_j+h_{ab}(w_j).
\]
Such degrees follow from the word filtration after removal
of the scalar factor, equivalently by reduction modulo the
positive-degree variables. Put $S$ equal to the matrix of the
inclusion at $\Delta_p=1$ in these bases. It is invertible by
Theorem~\ref{t:division}. By homogeneity the $(i,j)$ entry
before evaluation is $S_{ij}\Delta_p^{t_j-d_i}$ when $S_{ij}\ne0$,
and zero otherwise. In particular
\begin{equation}\label{e:capacity}
  \rho_p=\min_{S_{ij}\ne0}(t_j-d_i)
        \ \ge\ \max\{0,\min_j t_j-\max_i d_i\}.
\end{equation}
If both pieces are constant then $d_i=0$ and equality holds
on the right in \eqref{e:limit}. This argument puts no
condition on the degrees of any other pieces.

Take $0\le b_p\le\rho_p$ and put
\[
  B_\pi=\prod_{p\ {\rm inside}\ \pi}\Delta_p^{b_p},
  \qquad M^b_\pi=B_\pi^{-1} M_\pi\subseteq M_{\zero}.
\]
Divisibility holds since the distinct linear forms are pairwise
relatively prime. We have
\begin{equation}\label{e:shift}
     M^b_\pi=\bigcap_{p\ {\rm inside}\ \pi}\Delta_p^{-b_p}L_p .
\end{equation}
At each height-one prime the two sides agree by
Proposition~\ref{p:pair}, since at most one $\Delta_p$ is a
nonunit. Both sides are intersections of free submodules
and thus determined by these localizations. In particular
the shifted modules form a diagram of inclusions. The matrix
for $M^b_\pi\to M^b_\sigma$ in the divided bases is the old
matrix divided by $B_\pi/B_\sigma$. It is invertible after
inverting the newly separated differences. Shifting
\eqref{e:char} replaces $F_0$ by $F_b$. All degrees remain
nonnegative.

\subsection{A determinant check}

Here is a direct argument for the intersection, applicable
also to the splines in Section~\ref{s:bridge}. Suppose the
maps to the separated module factor through each internal
pair map. In word bases let $A_0$ be the full matrix into
the separated module and $B_p'$ the one for just the pair
$p$, with all other pieces separated. Thus $A_0=B_p'T_p$.
The diagonal exponents add over pairs, so
\[
  \det A_0\doteq\prod_p\det B_p',\qquad
  \det B_p'\doteq\Delta_p^{\sum_w(h_{ab}(w)-b_p)} ,
\]
where $\doteq$ denotes equality up to a unit. The sum runs
over the admissible permutations of the tuple, and $b_p=0$
in the unshifted case. These determinants are computed before
identifying any variables. If $v=B_p'x_p$ for all internal
pairs, then
\[
        \operatorname{adj}(A_0)v
           =(\det B_p')\operatorname{adj}(T_p)x_p .
\]
Every coordinate on the left is divisible by the pairwise
relatively prime determinants, hence by their product. Division
by $\det A_0$ gives a preimage of $v$. This argument does
not need the differences to generate comaximal ideals.

\subsection{The coefficient rule for constant pieces}

Write $U_a$ for the graded representation on one piece after
removing the polynomial variable. The scalar torus of that
piece acts trivially, so this is just the corresponding
nonequivariant kernel, with the same degree shift. Put
\[
 U=\Ind_{\prod_a\fS_{n_a}}^{\fS_n}\bigotimes_a U_a,\qquad
 U_p=\Ind_{\fS_{n_a}\times\fS_{n_b}}^{\fS_{n_a+n_b}}
                                      (U_a\otimes U_b).
\]
The separated module is $A\otimes U$. When the pieces are
constant all the $U_a$ are concentrated in degree zero.
On the pair alone, over the difference ring, put
\begin{equation}\label{e:pairflag}
   D^p_j=\{v\in U_p:\ \Delta_p^j v
           \text{ is in the shifted pair image}\}
                     \qquad(j\ge0).
\end{equation}
This is an increasing equivariant filtration, eventually
full by localization. Set $D^p_{-1}=0$. The degree $j$ part
of the shifted image modulo its multiple by $\Delta_p$ is
$D^p_j/D^p_{j-1}$, so the associated graded characteristic
is $F_b(p)$.

Induce $D^p_j$ with the other factors to obtain
$\widetilde D^p_j\subset U$. Then $M^b_\pi$ consists of
precisely the polynomials $v(\by)$ with values in $U$ such
that for every pair $p$ internal to $\pi$
\begin{equation}\label{e:concrete}
 [\Delta_p^j]v(\by)\ \in\
       \C[y_i:i\ne b]\otimes\widetilde D^p_j,\qquad j\ge0 .
\end{equation}
Here $y_b=y_a+\Delta_p$ in taking the coefficient. This
follows from \eqref{e:shift}, block induction and homogeneity
over the difference ring. In particular these simultaneous
conditions give free modules for the data under consideration.
The empty intersection is the separated module.

\subsection{Varying internal degrees}\label{s:weighted}

The same rule has a weighted version. For the pair alone write
$U_p=\bigoplus_d U_p[d]$ in its separated grading, and let
$R_p$ act by $\Delta_p^d$ on the summand $U_p[d]$.
For $u_p^b$ the shifted pair map define
\begin{equation}\label{e:weightflag}
 D^p_j=\{v\in U_p:\ \Delta_p^j v\in
                           R_p\,\im u_p^b\}.
\end{equation}
Extend $R_p$ to the whole tuple by induction, acting as the
identity on all other factors. Replace $v(\by)$ on the left
in \eqref{e:concrete} by $R_p v(\by)$, using the corresponding
operator for each pair.

\begin{prop}\label{p:weightflag}
This test recovers $M^b_\pi$, and $D^p_\bullet$ has associated
graded characteristic $F_b(p)$. In the coordinates of
\eqref{e:capacity}, with target basis from homogeneous bases of
$U_p[d]$, one has
\[
       D^p_j=\operatorname{span}\{S_{\bullet l}:
                                            t_l-b_p\le j\}.
\]
\end{prop}
\begin{proof}
In $R_p\,\im u_p^b$ the generator from column $l$ is just
$\Delta_p^{t_l-b_p}S_{\bullet l}$. The columns at $1$ are a
basis. Thus membership is equivalent to the indicated
coefficient tests. The map $R_p$ is injective and equivariant.
It turns the graded target into a module with the ordinary
polynomial grading on the image, preserving total degree.
Reducing that image modulo its own multiple by $\Delta_p$
now gives the characteristic assertion. Extending the pair
test to the other factors and applying \eqref{e:shift} proves
the claim.
\end{proof}

\smallskip
\noindent\emph{A common system of coordinates.}
Here are details on comparing these tests at different pairs.
Use the lifts of Section~\ref{s:lifts}. Index a basis of $U$
by the assignment of the $n$ flag steps to pieces and one
basis element per piece. Within each piece number its assigned
steps increasingly. A permutation of all steps transports
the assignment and acts on the factors by the permutations
between the old and new numberings. For $p=\{a,b\}$ first
reserve the union of its two sets of steps, then use an
ordinary shuffle of $n_a$ and $n_b$ inside that ordered union.
This is a bijective reindexing, independent of the lifts.

Fix the outer assignment and the basis elements off the pair.
In these coordinates the test for the unshifted pair image
on the tuple is exactly membership on every such slice in
the image on the pair alone, extending scalars in the remaining
variables. This is the product assertion of
Proposition~\ref{p:pair}, before taking any coefficients or
imposing any shifts. It commutes with taking out the common
factor $\Delta_p^{b_p}$. In particular the image is closed
under projection to any fixed total degree of the factors off
the pair and under setting either one of $y_a,y_b$ and all variables
outside $p$ to zero with $\Delta_p$ fixed.

Equivalently one can weight by $\Delta_p$ to the \emph{total}
internal degree in $U$ instead of using $R_p$. On a slice
of degree $h$ off the pair this multiplies by an extra
$\Delta_p^h$. For that slice the test on coefficient $j$ is
then $D^p_{j-h}$, with negative levels zero. This follows by
shifting the coefficient index, including for nonsimple
summands. It is important to use the same prescription on
both sides of a comparison.

\subsection{From filtrations to polynomials}

If $U_p$ is multiplicity-free after forgetting its grading, each submodule is the sum of a
subset of the distinct simple summands. Indeed two isomorphic
simple submodules must coincide, since otherwise their sum is
direct. Thus $D^p_j$ is uniquely determined by $F_b(p)$, by
including each summand from its first degree onwards.
An identification of the graded one-piece representations
induces compatible identifications on every pair and on $U$,
preserving $R_p$. In particular, if a pair type occurs at
degree $d$ in $U_p$ and degree $t$ in $F_b(p)$, its condition
on the unweighted coordinates is divisibility by $\Delta_p^{t-d}$.
Here $t\ge d$, since the pair map is polynomial and becomes
an isomorphism at $\Delta_p=1$.

Apply the coefficient rule to the one-block partition on
any subtuple $I$. Multiply the resulting graded character by
$(1-q)^{|I|}$ to get $F_b(I)$. This proves reconstruction
and, once the diagram case is verified, Corollary~\ref{c:rect}.
It also gives a finite algorithm. One can work separately on
the multiplicity space of each type in $U$, using total degrees
through the maximum possible exponent in \eqref{e:slice}.
For constant pieces the number of short pairs between pieces
already suffices.

For example, to compute the coefficient of $s_\lambda$ for
a nonempty tuple of diagrams $I$, let $h_d$ be the multiplicity
of type $\lambda$ in the degree $d$ solution space of
\eqref{e:concrete}, with $h_d=0$ for $d<0$. For each pair
$p=\{a,b\}$ substitute $y_b=y_a+\Delta_p$ and project each
coefficient of order $j\le d$ to $U/\widetilde D^p_j$.
Setting all these projections to zero gives one finite linear
system in the coefficients of a homogeneous polynomial.
The required coefficient of $q^d s_\lambda$ is
\[
             \sum_{i=0}^{|I|}(-1)^i\binom{|I|}{i}h_{d-i}.
\]
It suffices to run through $d=\sum_{a<b,\ a,b\in I} n_a n_b$,
even if only the sizes and filtration data are given. Each
pair of boxes contributes at most one inversion and the shifts
are nonnegative. This bounds the degrees to test, without a
claim about the cost of solving the systems.

%% file: collisions/poset.tex
\section{From restrictions to a connected representation}\label{s:poset}

Here is the partition argument we use from \cite{Splines}.
Write $\zero,\one$ for the discrete and one-block partitions.
Let $R=\C[z_1,\ldots,z_{r-1}]$, $z_r=0$ and
$s=r-1$. Suppose $N_\pi$ are finite graded free modules
over $R$, with compatible degree zero maps
$u_{\pi\sigma}:N_\pi\to N_\sigma$ for $\sigma\le\pi$
in $\Pi_r$, including the identity for equality. Suppose
a finite group acts compatibly, fixing $R$. For a cut
(two-block partition) $\eta$ require that
$u_{\pi,\pi\wedge\eta}$ become invertible after inverting
\[
        P_\eta=\prod_{i<j,\ i\not\sim_\eta j}(z_j-z_i).
\]
This condition only involves splitting across one cut.

\begin{lem}\label{l:regular}
Let $C^0\to\cdots\to C^s$ be a complex of finite free
graded $R$-modules. Suppose powers of the $s$ coordinates
annihilate its cohomology. Then the complex is exact below
degree $s$ and its top cohomology is finite-dimensional
over $\C$.
\end{lem}
\begin{proof}
Set the coordinates
to zero one at a time, and denote by $C_j$ the complex
after $j$ steps. Multiplication by the next coordinate
is injective on terms, with cokernel $C_{j+1}$. Thus by
the long exact sequence an annihilator of the cohomology
of $C_j$ has square annihilating that of $C_{j+1}$.
The remaining coordinates still act
nilpotently on cohomology. By descending induction on $j$,
$H^i(C_j)=0$ for $i<s-j$. Indeed the assertion is
vacuous at $j=s$. In the indicated range
$H^{i-1}(C_{j+1})=0$, so the next coordinate acts
injectively as well as nilpotently.

Finally, a finitely generated module annihilated by powers
of all coordinates is finite-dimensional.
\end{proof}

\begin{prop}\label{p:connected}
If the graded characters are $f_\pi/(1-q)^s$, there is
a finite graded representation of character
\begin{equation}\label{e:general}
         \frac{1}{(q-1)^s}
           \sum_{\pi\in\Pi_r}(-1)^{|\pi|-1}
                         (|\pi|-1)!\, f_\pi .
\end{equation}
This construction sends a morphism that is surjective
at $\zero$ to a surjection.
\end{prop}
\begin{proof}
Use the complex
\[
    C^i=\bigoplus_{\pi_0<\cdots<\pi_i=\one}N_{\pi_0}.
\]
A cochain has value zero on tuples with repetitions or
not ending at $\one$. The differential is the alternating
sum of omissions, using $u_{\pi_1,\pi_0}$ on omitting
the first entry. Composition gives $d^2=0$. After
inverting $P_\eta$ use $m(\pi)=\pi\wedge\eta$. A contracting
homotopy from degree $i$ to $i-1$ is
\begin{align*}
 (Tc)(\pi_0,\ldots,\pi_{i-1})={}&
     u_{\pi_0,m(\pi_0)}^{-1}
       \sum_{j=0}^{i-1}(-1)^j c\big(m(\pi_0),\ldots,m(\pi_j),
                                       \pi_j,\ldots,\pi_{i-1}\big).
\end{align*}
Indeed the faces off the doubled position cancel in
$dT+Td$ by naturality. The others telescope to the
identity minus the transported pullback along $m$,
zero for that last term since $m(\one)<\one$.
So a power of each $P_\eta$ kills cohomology. Their
only common zero is the origin, since otherwise the
zero coordinates, including $r$, give a cut with
nonzero product. Lemma~\ref{l:regular} applies with
the coordinate annihilators supplied by the Nullstellensatz.
For $r=1$ the assertion is immediate over $R=\C$.

The representation is $H^s$. In the Euler characteristic
the alternating count of chains from $\pi$ to $\one$
is the M\"obius number of the partition lattice on
$|\pi|$ elements. Its value in \eqref{e:general}
follows, for example, since the exponential generating
function of these numbers composes with $e^x-1$
to give $x$, hence is $\log(1+x)$. The sign $(-1)^s$
from the top degree gives the displayed denominator.
All chains of length $s$ start at $\zero$, proving
the surjection assertion.
\end{proof}

\begin{proof}[Proof of the positivity in Theorem~\ref{t:slices}]
For $\pi\in\Pi_r$ take the partition $\widehat\pi$ of
the pieces obtained by pulling back under $c$, and put
\[
             N_\pi=M^b_{\widehat\pi}\otimes_A R ,
             \qquad y_i\longmapsto z_{c(i)} .
\]
Use this base change on the maps between the free modules.
No injection into the original ambient space is needed
after base change. Removing the free variables gives the
numerator of the character by an equivariant choice of
homogeneous generators, using averaging. Hence
$f_\pi=\prod_{B\in\pi}F_b(c^{-1}B)$. On splitting
across a cut, every newly separated difference becomes
invertible on inverting $P_\eta$. The inverse over that
localization also specializes. Proposition~\ref{p:connected}
now gives exactly \eqref{e:cum}. All generators have
nonnegative degrees.
\end{proof}

%% file: collisions/differences.tex
\section{Monotonicity and mixed differences}\label{s:diff}

Use a fixed label set of pieces and identify the graded
one-piece representations $U_a$ throughout. For a change
of the data call the change an \emph{increase} if
\[
                     (D^p_j)'\subseteq D^p_j
                         \qquad\text{for every $p,j$}.
\]
Thus the subspaces can appear later. We use
\eqref{e:pairflag} or, in general, \eqref{e:weightflag}.
With multiplicity-free pairs this is precisely the exponent
comparison of Theorem~\ref{t:comparison}.

For a family of realizations it suffices to identify each
one-piece representation with the corresponding one at a
single reference vertex. Equality of the graded one-piece
functions gives such identifications by semisimplicity.
Take their tensor product on each assignment of steps.
The formula for the action in Section~\ref{s:weighted}
shows equivariance. In the slice coordinates for $p$ the
matrix between two fixed choices of basis elements off the
pair is the induced map on $p$ times the product of the
corresponding entries on the other factors, or zero between
different outer assignments. A nonzero scalar here forces
the same degree $h$ off the pair. Thus the shifted tests at
$j-h$ are transported by the same maps on every slice. The
maps between vertices, obtained by going through the reference
vertex, compose independently of the intermediate vertex.
With multiplicities, containment of the actual filtrations
must be checked under these common identifications.

\begin{proof}[Proof of Theorem~\ref{t:comparison} given the pair rule]
The coefficient tests give an inclusion of the new module
in the old one for every partition of the pieces. The
operators $R_p$ are unchanged. These inclusions commute with
all refinements and become isomorphisms on inverting the
changed differences. Indeed each pair condition becomes
vacuous on inverting its difference, and localization commutes
with finite intersections.

Work first with all pieces. For the one-block partition put
$y_i=\lambda_i z$ with the $\lambda_i$ pairwise distinct. The
map between free $\C[z]$-modules becomes invertible on
inverting $z$, hence has zero kernel and finite-dimensional
cokernel. The cokernel has character
$(F([k])-F'([k]))/(1-q)$. The same argument on each subtuple
proves the first assertion, with zero difference for the
empty set.

For the second, specialize by colors as in
Section~\ref{s:poset}. At the discrete color partition,
only the within-color conditions occur, so the comparison
there is an isomorphism. Proposition~\ref{p:connected}
gives a graded surjection from the new connected representation
to the old one. Its kernel has the asserted characteristic.
\end{proof}

For the mixed version let $E$ be a forest on the colors,
including possible isolated vertices. For each edge specify
an increase of the data on pairs joining its two colors.
It may change several pairs of pieces. Assume that for every
$J\subseteq E$ the data with exactly the changes in $J$ are
realized, with fixed identifications of the one-piece spaces.
This means that each pair filtration uses just its original or
its specified new value according to membership of its edge
in $J$. All other pair filtrations are fixed. Write $F^J$ for
the resulting functions and, for any such family, put
\[
       \partial_E B=\sum_{J\subseteq E}
                              (-1)^{|E|-|J|} B^J .
\]
No deformation through the realizations is needed. In the
multiplicity-free case the hypotheses can be checked from
the graded polynomials alone, using the same labels at
every vertex even if the tuple orders vary.

\begin{thm}\label{t:forest}
Under these hypotheses both
\[
      \frac{\partial_E F([k])}{(q-1)^{|E|}},
          \qquad \partial_E\kappa_c(F)
\]
are Schur positive. The second is the graded characteristic
of the joint kernel of the $|E|$ maps from the fully changed
connected representation undoing one change. The first has
the same description for a coarser coloring.
\end{thm}
\begin{proof}
Put $s=r-1$ and $t=|E|\le s$. The case $t=0$ is just
positivity for the original coloring and for one color.
For $t>0$ take the partition complex of
Section~\ref{s:poset} at every vertex $J$, after the color
substitution. Vertically use its differential $d$, and
horizontally the signed cube differential $\delta$ undoing
changes. Thus bidegree $(p,j)$ consists of the terms with
$t-|J|=p$ in partition degree $j$. Give the arrow removing
$e$ the sign $(-1)^{|\{f\in E\setminus J:f<e\}|}$ for a
fixed edge ordering. The maps before specialization are
inclusions into a common module. Consequently all unsigned
squares commute also after specialization and $d\delta=\delta d$.

\smallskip
\noindent\emph{Rows near the top.}
Every row $j>s-t$ is exact, including at its two ends.
Indeed fix a chain $\pi_0<\cdots<\pi_j=\one$. Its first
partition has at least $j+1>r-t$ blocks. A partition keeping
all edges internal would be coarser than the component
partition of $E$, which has $r-t$ blocks. Some edge therefore
joins different blocks of $\pi_0$. Its arrows on this
chain are isomorphisms, since no changed pair for this edge
occurs in the defining intersection. Toggling that edge,
using the inverse and the same incidence sign in the reverse
direction, contracts this summand of the row. The edge may
depend on the chain.

\smallskip
\noindent\emph{Passing to the top quotients.}
Each column is exact below $s$. We show the horizontal cube
on the vertical $H^s$ is exact in every positive degree $p$.
Lift a cocycle to $x_p$ in bidegree $(p,s)$. If $p<t$, write
$\delta x_p=d x_{p+1}$. Continue to $x_t$ with
\[
       x_i\text{ in bidegree }(i,s+p-i),\qquad
       \delta x_i=d x_{i+1}\quad(p\le i<t).
\]
Indeed $d\delta x_i=\delta d x_i=0$ for $i>p$, and the
column is exact there. Since $\delta x_t=0$, we can work
backwards. All rows used have index at least $s+p-t>s-t$.
Write $x_t=\delta y_{t-1}$ and, successively,
$x_i-dy_i=\delta y_{i-1}$, since the left side is horizontally
closed. For $p=t$ the first equality already suffices.
Thus the original cocycle is a boundary modulo $d$.

The degree-zero cohomology of this horizontal cube is exactly
the stated joint kernel. Taking its Euler characteristic
proves the cumulant assertion, since the vertex $J$ occurs
with sign $(-1)^{t-|J|}$.

\smallskip
\noindent\emph{Recovering the ordinary difference.}
Identify one representative from each component of $E$ with
all the other representatives, keeping the remaining colors
distinct. This makes a tree on $t+1$ colors, with the same
$t$ edges. All changes still join their specified two colors,
and there are no new changes within a color. In the mixed
difference of the cumulant for this new coloring, each proper
partition separates the ends of some tree edge. Its product
of block polynomials is independent of that toggle, by
reconstruction on the blocks. Only the one-block term remains.
Its denominator is $(q-1)^t$, proving the other assertion.
\end{proof}

The triangle in Section~\ref{s:examples} shows that both
conclusions can fail in the presence of a cycle.

\begin{cor}\label{c:placed}
For constant pieces it suffices to place the separated
representation of each realization equivariantly in the
same $\fS_n$-module $W$ by an isomorphism. Compare there
the induced spaces $\widetilde D^p_j$ of
\eqref{e:concrete}. Inclusion of every new space in the old
one for pairs inside a partition implies the ordinary
comparison for its product of block polynomials. This
includes the full tuple for the one-block partition.
With inclusion for all pairs and equality within each color,
the cumulant comparison follows. Theorem~\ref{t:forest} also holds
with its change conditions imposed on these spaces in $W$.
No multiplicity bound or factorization of the isomorphisms
over pieces is required.
\end{cor}
\begin{proof}
In the common coordinates every test refers to the very
same coefficient vector in $W$. Hence inclusion gives
the module maps of the preceding proofs, with equality
whenever the affected pairs are absent. The maps are
identities on the common ambient module before restricting
the sources. They therefore compose on every square.
For a subtuple alone apply the statement with placements
for that subtuple.

One can also use the permutation rows of
Section~\ref{s:bridge}. Extend each prescribed identification
with a reference separated space to the surrounding regular
representations. Indeed the two invariant complements have
the same character by subtraction, hence are isomorphic.
Compose the extensions through that reference. This gives
commuting squares even on the ambient spaces and restricts
to the prescribed maps, regardless of the extensions chosen.
\end{proof}

%% file: collisions/tableaux.tex
\section{Arbitrary skew diagrams}\label{s:tableaux}

Each piece will be a single skew diagram as in
Section~\ref{s:intro}. We use two kinds of conditions
on its entries. To work with rises instead of inversions,
reverse the alphabet on any finite set of letters.
We return to the original alphabet at the end.

\subsection{The long pairs}

List the nonempty columns of the tuple in diagram order,
and within each diagram from right to left. If there
are $p$ columns, give each box in the $j$th column in
this list position
\[
                 x-y+\frac{j}{p+1}.
\]
Number the vertices by increasing position. Declare all
pairs at distance at least one long. Also declare each
horizontal adjacency within a diagram long, from the
left box to the right box. These additional pairs have
distance $1-1/(p+1)$, so enlarging their intervals
strictly gives long pairs of distance at least one.
They are minimal long pairs. The short pairs between
different diagrams are exactly the original attacks.
A vertical adjacency from the upper box to the lower
box has distance exactly one.

Require all horizontal adjacency entries of the matrix
to equal one. Take $f_a$ to be the sum of the vertical
adjacency entries within the diagram $D_a$. The horizontal
constraints are invariant under unitriangular conjugation
by minimality. We check carefully the sum for the vertical
condition.

\begin{lem}\label{l:squares}
Each $f_a$ is invariant on the specified affine space.
\end{lem}
\begin{proof}
Use \eqref{e:balance} and sum over the vertical entries of
one diagram. Any long entry of $N$ or $M$ strictly inside
such an interval has distance less than one and hence must
be horizontal. Its value is one on both matrices by minimality.
A contributing horizontal entry in $ZN$ starts at the upper
box. In $MZ$ it ends at the lower one.

These configurations complete to squares. If the upper box
has both a right neighbor and a box below, the lower right
box exists, since the lower row extends at least as far right.
If the lower box has a left neighbor and a box above, the upper
left box exists, since the upper row begins at least as far left.
Write a square as
$\begin{smallmatrix}A&B\\ C&D\end{smallmatrix}$. Its order
is $A,B,C,D$, with $B$ preceding $C$ at their common content.
The contribution of the square to the two vertical entries
in \eqref{e:balance} is
\[
                   Z_{CB}N_{BA}-M_{DC}Z_{CB}=0 .
\]
These pairs exhaust all terms, even when other vertices
intervene in the total order. This proves invariance under
the full group.
\end{proof}

At a coordinate flag the horizontal equations require
a weak decrease to the right. The vertical entries are
free on nonrises and zero on rises. Their sum vanishes
identically on the coordinate slice precisely when
there is a strict rise from each upper box to the lower
one. Thus the admissible words are the reversed-alphabet
semistandard fillings. On these words $d_a$ counts the
internal short rises, since the horizontal constraints
remain independent.

\subsection{Constant internal degree}

We include a direct check that $d_a$ is constant. Take
two columns of the same diagram with the left one
called $A$, the right one $B$, and their horizontal
distance denoted by $h\ge1$. Before excluding the
horizontal adjacencies, the internal pairs of distance
less than one between the columns are, in row notation,
\[
              A_y\longrightarrow B_{y+h-1},
              \qquad B_{y+h-1}\longrightarrow A_{y-1}.
\]
The first kind cannot rise in the reversed alphabet.
The second always rises. In fact its right box is
strictly higher, and one can move right and then up
within the diagram from the left box to the right one.
The same comparison with weakly higher applies to
the first kind. These paths exist by the row and
column interval property of skew diagrams, since the
right endpoints of rows weakly decrease going up.
Horizontal adjacencies were of the first kind only.
There are no internal short pairs in one column.
This proves constancy.

Subtracting the internal degree leaves exactly the
inversions between diagrams in the original alphabet.
For any finite alphabet, the symmetric function
\eqref{e:slice} is unchanged by reversing its variables.
Thus the equality with $G_b$ holds as a symmetric
function. All minima can be taken in an
alphabet of size $n$, by replacing the distinct letters
in a filling by their ranks. In particular the minimum in
\eqref{e:limit} is the prescribed $m_{ab}$. Theorems~\ref{t:main}
and~\ref{t:comparison} and Corollary~\ref{c:rect}
follow from the preceding constructions.

The argument for the normalization only used the
internal constancy and the minimum of a single pair.
In particular we did not have to assert that all
pair minima can be attained simultaneously. For
diagrams one can also see simultaneous attainment
directly by filling every column from the bottom
with $1,2,\ldots$ as in \cite[Lemma 3.1]{Splines}.

\subsection{A second verification from the spline modules}\label{s:bridge}

For the diagram results one can omit
Sections~\ref{s:slices}--\ref{s:collision}. We spell out how to
use \cite[Theorem 5.1, Lemma 6.1 and (6.2)]{Splines} and how to
recover the subspaces on individual pairs. This proof also gives
a version directly on words with repeated letters.

\smallskip
\noindent\emph{Normalized images.}
Give the diagrams distinct labels, using one variable $y_a$
per diagram. For a partition $\pi$ of the diagrams use the
positions at the start of this section. Make an edge for each
distance less than one within a block, \emph{including}
horizontal adjacencies. Splines assign polynomials in box
variables $t_i$ to permutations $w$ of the labels on the boxes,
subject to
\[
                 f(w)-f(w(i\,j))\in(t_i-t_j)
                    \quad\text{on each edge $\{i,j\}$}.
\]
The group permuting labels acts on the left and fixes the
variables. On the right alternate positions within each column,
leaving variables fixed. With $s_1$ identifying box variables
within each column $A$ to $u_A$, and $s_2$ sending $u_A$ to
$y_a$ in its diagram $a$, take the image of
\begin{equation}\label{e:spline}
   f\longmapsto B_\pi^{-1}s_2
       \left(D_{\rm int}^{-1}s_1\Alt f\right).
\end{equation}
Here $D_{\rm int}$ is the product of $(u_A-u_B)^{m(A,B)}$
over column pairs in the same diagram. The exponent is the
sum of $\lfloor(|P|-1)/2\rfloor$ over the path components
on those two columns, retaining just the edges between them.
Both divisions are polynomial in the indicated order by
\cite[Section 4, (4.1)]{Splines}. Reversing a difference
only changes a unit.

The results cited above give graded free images $M_\pi^b$
with characteristic $\prod_{B\in\pi} G_b(B)/(1-q)^k$ and
inclusions on refinement. In word bases the transition
diagonals are, up to signs,
\[
      \prod_{\{a,b\}\ {\rm newly\ separated}}
                \Delta_{\{a,b\}}^{\inv_{ab}(w)-b_{ab}} .
\]
The ambient function space retains every row, including
invalid fillings. Valid permutations index the basis columns
and the square minor used to read the diagonals. The
determinant check in Section~\ref{s:pairs} therefore gives
\eqref{e:shift}, and the maps become invertible after
inverting the newly separated differences.

\smallskip
\noindent\emph{Block compatibility.}
Fix the sets of labels sent to the blocks of $\pi$. The
ambient space on this assignment is the tensor product
over $\C$ of the polynomial-valued function spaces in the
blocks. The spline condition for each block involves just
that factor. For instance quotienting by a difference in
that block tensors its quotient with the other factors.
Choosing a vector space complement to the kernel in each
factor now shows that the simultaneous solutions are exactly
the tensor product of the block spline spaces. Alternation,
substitutions and both divisors in \eqref{e:spline} are
blockwise, so the same is true of the images. This is an
identity of subspaces in the original ambient space.
Relabeling induces to $\fS_n$. All iterated splittings use
the same final assignments of labels. In particular the
separated degree-zero spaces and the pair maps are the
ones obtained from the pieces and pairs in isolation.

\smallskip
\noindent\emph{One difference variable.}
For a pair choose a box in piece $a$. Use its variable as
common coordinate and subtract that variable from every
other box variable. The congruences involve only differences,
so they hold coefficientwise in the common coordinate.
At the two substitutions take the column and diagram of the
same box as references. Both divisors involve only differences,
and the position permutations do not move variables.
Consequently the pair image is extended from
$\C[\Delta_p]$. The separated target is generated in degree
zero. The coefficient rule \eqref{e:concrete} applies, as do
Sections~\ref{s:poset} and~\ref{s:diff}. In particular the
inclusions are formed before any identification by colors.
Their matrices between free modules can then be specialized,
even when an individual difference becomes zero.

\smallskip
\noindent\emph{A local test on words.}
Fix any finite alphabet. For each content, passage to Young
invariants replaces permutation rows by word rows, by averaging.
Equivalently one can take all words at once as the direct sum
over contents. Define the single-piece subspaces using
\eqref{e:spline} on one piece in degree zero. For a pair take
the span of the evaluations of its homogeneous generators
of degree at most $j$ at any distinct values of $y_a,y_b$.
This is $D^p_j$ on the given words, since a homogeneous
generator over the difference ring is a constant vector
times a power of $\Delta_p$. Any other homogeneous basis
over the full ring gives the same spans. Indeed a vector
of degree at most $j$ uses only basis vectors through $j$,
and this applies in both directions before evaluation.
The rule is independent of the chosen distinct values.

For a polynomial vector on all words, membership in the
separated space can be tested one piece at a time on every
coefficient, fixing the letters off that piece arbitrarily.
For each retained pair do the same with the coefficient of
$\Delta_p^j$ and the remaining variables, fixing letters
off the pair and testing in its local level $j$.
Indeed for fixed contents in the blocks the ambient row
space is a tensor product. The condition on every slice
in one factor is membership in the tensor product with
that factor restricted, by expansion in the coordinate
basis on the complement. Conditions in disjoint factors
intersect by the complement argument above. Now apply
\eqref{e:shift} to the resulting pair spaces. In particular
the test does not identify rows merely because their
monomials agree.

\smallskip
\noindent\emph{Finite readout.}
For a subtuple with $n$ boxes take $n$ letters. For each $j$ solve
the preceding linear conditions on homogeneous vectors of
degree $j$. Only monomials of this degree are needed, since
the changes of coordinates are linear. Evaluate at one fixed
point with distinct diagram coordinates and keep the rows in
which each letter occurs once. Let $W_j$ be the span of the
answers through degree $j$, with $W_{-1}=0$. Projection to
these rows recovers the permutation calculation, since the
spline spaces split by content. At this point the free
generators are independent by the triangular minor, and
$W_j$ is spanned by precisely the generators of degrees at
most $j$. Hence $[q^j]G_b=\ch W_j-\ch W_{j-1}$. Stop at
the number of attacks minus the sum of the shifts, or simply
at $\sum_{a<b} n_a n_b$ using only the piece sizes, since
a pair of boxes contributes at most once. This works with
multiplicities and gives the answers in all alphabets.

This finishes the spline proof. Neither proof requires an
identification of the geometric and spline filtrations
inside a multiplicity space.

%% file: collisions/orders.tex
\section{Order profiles with disjunctive conditions}\label{s:orders}

Here is an application in which some of the equations require
at least one comparison in a list. We work directly with the
integer orders. Choose any positive $d,e$ and let
$m\ge1$. For $1\le i\le m$ and $\alpha\in\Z/e\Z$ choose
integers $b_{\alpha i}$ such that
\begin{equation}\label{e:individual}
        b_{\alpha i}\equiv\alpha\bmod e,\qquad
        b_{\alpha i}+d\ge b_{\alpha+d,i}.
\end{equation}
These $b$'s are orders, unrelated to pair shifts. Select
some consecutive pairs $i,i+1$ for which
\begin{equation}\label{e:pairorders}
      b_{\alpha i}+d\le b_{\alpha+d,i+1}\quad
        \text{for every $\alpha$},
\end{equation}
with at least one equality for each selected pair.
Place vertex $(\alpha,i)$ at $b_{\alpha i}+\epsilon i$,
where $0<\epsilon<1/(m+1)$. Pairs of distance at least
$d$ are long. Group the indices $i$ into pieces, keeping
each selected pair together. Impose the following rules.
\begin{enumerate}
 \item At each equality in \eqref{e:individual} require
       $w_{\alpha i}\ge w_{\alpha+d,i}$.
 \item For each selected pair require
       $w_{\alpha i}\ge w_{\alpha+d,i+1}$ at \emph{some}
       equality in \eqref{e:pairorders}.
\end{enumerate}

\begin{cor}\label{c:orders}
The generating functions on these words, weighted by $q$
per short rise, have Schur-positive cumulants for every
coloring of the pieces. No coprimality condition is needed.
\end{cor}
\begin{proof}
At each equality of the first rule set the corresponding
matrix entry to one. These entries have length $d$ and are
minimal long entries. Conversely a distance exactly $d$
requires equal indices $i$ and a residue change by $d$,
so it is one of these entries. For each selected $i,i+1$ set
the sum of the entries at the equalities of the second rule
to one. The supports are nonempty and pairwise disjoint.
Take $f_a=0$ for all pieces.

To see the invariance of each sum, use \eqref{e:balance}.
Its positions span distance $d+\epsilon$. Distinct positions
are at least $\epsilon$ apart, with equality possible only
for consecutive indices at the same integer order. Thus
each term contributing on the right uses a long entry at
distance exactly $d$, fixed at one in both matrices.

Fix a tie $b_{\beta i}=b_{\beta,i+1}$. The entry of $Z$
from $(\beta,i)$ to $(\beta,i+1)$ occurs once in each
product. Indeed \eqref{e:individual} for $i+1$ and
\eqref{e:pairorders} force
$b_{\beta i}+d=b_{\beta,i+1}+d=b_{\beta+d,i+1}$. Using
\eqref{e:individual} for $i$ at $\beta-d$ gives
$b_{\beta-d,i}+d=b_{\beta i}=b_{\beta,i+1}$.
These give the term of $MZ$ leaving the tie and the
term of $ZN$ arriving there. All possible terms have
this form, proving invariance. On a coordinate slice a
sum equation survives exactly when one of its entries
remains free. Each surviving equation keeps rank one.
The degree is therefore the number of short rises,
with minimum zero by constant labels. Apply
Theorem~\ref{t:slices}.
\end{proof}

For example take $d=3$, $e=2$ and two columns of orders
$(0,1),(4,3)$ in a single piece. In increasing order the
four positions have integer parts $0,1,3,4$. Short rises
are adjacent rises. Selecting the pair imposes
$w_1\ge w_3$ or $w_2\ge w_4$. Its polynomial is
\[
                  s_4+3q s_{31}+q^2(s_{22}+2s_{211}).
\]
For a direct calculation put $v=q-1$ and read the word
backwards as $a,c,b,z$. The rejected words satisfy
$a>b$ and $c>z$. On this set
\[
  [a>c]+[c>b]=1+[a>c>b],
\]
where brackets denote indicators. The weight is therefore
$q(1+v[a>c>b])(1+v[b>z])$. After taking out $q$, the
constant and quadratic terms give $e_2^2$ and $v^2e_4$.
For the linear term the two conditions, including rejection,
are $a>c>b,\ c>z$ and $a>b>z,\ c>z$. Relabel the last
three letters in the second to get $a>c>b,\ z>b$, without
changing monomials. Given $a>c>b$ the two indicators now
sum to $1+[c>z>b]$, also when $z$ equals $b$ or $c$.
The rejected sum is
\[
           q\big(e_2^2+v(e_1e_3+e_4)+v^2e_4\big).
\]
Subtract this from the four-vertex path polynomial in
Section~\ref{s:examples} and apply Pieri's rule.

%% file: collisions/examples.tex
\section{Consequences and limits of reconstruction}\label{s:examples}

\subsection{Rows}

We give a short calculation of the known two-row formula
\cite[Example 4.10]{Tom1}, \cite[(2.11)]{Tom}. Consider rows
in tuple order, of lengths $a,b$ and starting contents $x,y$.
The shifts vanish, by taking constant labels. Tom's overlap
weight is
\[
 M=\begin{cases}
 \min\{(x+a-y)_+,b\},&x\le y,\\
 \min\{(y+b-x+1)_+,a\},&x>y .
 \end{cases}
\]
Here $z_+=\max\{z,0\}$. The pair polynomial is
\begin{equation}\label{e:rows}
            \sum_{j=0}^{\min(a,b)} q^{\min(M,j)}s_{a+b-j,j}.
\end{equation}

\begin{proof}
By positivity and the product at $q=1$, only the indicated
two-row types can occur. Use two letters and $j\le\min(a,b)$
copies of the larger one, of which $u$ occur in the first
row and $v=j-u$ in the second. The inversion count is the
sum of the lengths of
\[
 [x+a-u,x+a)\cap[y,y+b-v),\qquad
 [y+b-v,y+b)\cap[x-1,x-1+a-u).
\]
These are the equal-content and adjacent-content attacks,
respectively. For $x>y$ interchange the rows and use starts
$y,x-1$. This swaps the lengths, since a common translation
does not change either intersection. Thus assume $x\le y$.

Put $k=x+a-y-b+j$. Taking the smaller right endpoint minus
the larger left endpoint, truncated at zero, gives the score
$\min(M,f(u))$ with
\[
       f(u)=\begin{cases}
             \min(j-u,k-2u-1),&2u<k,\\
             \min(u,2u-k),&2u\ge k .
            \end{cases}
\]
In the first case the first intersection is empty. The
second has length at most $j-u$ and at most $x+a-y$, so
truncating further by $M$ has no effect. In the second
case the second intersection is empty and the first has
length $\min\{(x+a-y)_+,u,2u-k\}$.

The map $f$ permutes $0,\ldots,j$. Each branch is strictly
monotone and its values lie in this range. To compare a
left argument $u$ to a right argument $w$, if the left
minimum is $j-u$ then $2w-k\le 2j-k<j-u$. If the right
minimum is $w$ then $w\ge k>k-2u-1$. Otherwise the two
values have opposite parity. This proves injectivity.
The coefficient of $X_1^{a+b-j}X_2^j$ is therefore
$\sum_{i=0}^j q^{\min(M,i)}$. Subtracting the preceding
coefficient (zero for $j=0$) gives \eqref{e:rows} by the
two-variable alternant.
\end{proof}

Consequently the divisibility exponent on the summand of
type $(a+b-j,j)$ is $\min(M,j)$. Increasing graph weights
between different colors with row sizes fixed gives
coefficientwise Schur increases of cumulants. For the
ordinary polynomial the difference divided by $q-1$ is
Schur positive. Here both endpoints must be realized by
rows. For Theorem~\ref{t:forest} the entire specified cube
must be realized.

There is also a direct description of the coefficient
spaces. On permutations, the representation of one row
is trivial, generated by the constant function. In the
separated representation a basis is indexed by ordered
decompositions of the labels into sets of the specified
row sizes. Fix the sets off a pair and suppose $a\ge b$,
renaming the two rows if necessary. The remaining choices
are the $b$-subsets $S$ of a set of size $n'=a+b$.

\begin{prop}\label{p:indicator}
For $j<M$ the permitted coefficients of order $j$ in
\eqref{e:concrete} on these subsets are the span of
\[
            S\longmapsto{\bf1}_{D\subseteq S}
                            \qquad(|D|=j).
\]
For $j\ge M$ the whole space is permitted.
\end{prop}
\begin{proof}
In the pair spline for a permutation $w$ take
$\prod_{\ell\in D}(t_{w^{-1}(\ell)}-t_o)$ for a fixed box
$o$ of the row of size $a$. It satisfies even the congruences
on all transpositions, by identifying the two exchanged
variables. Each column has one box, so alternation and the
internal divisor are trivial. Substitution into the two
row variables gives $\pm\Delta_p^j{\bf1}_{D\subseteq S}$.
This proves the inclusion.

To see independence suppose $\sum_{D\subseteq S}a_D=0$
for all $b$-sets, with the sum on $j$-sets. For each
$E$ of size at most $j$ sum over $S$ avoiding $E$.
The sum of the $a_D$ with $D$ avoiding $E$ occurs with
factor $\binom{n'-|E|-j}{b-j}>0$, since $j\le b\le a$.
For a given $j$-set $D_0$ take the alternating sum of
the resulting zero sums over $E\subseteq D_0$. This
leaves only $a_{D_0}$. The span thus has dimension
$\binom{n'}j$. This is the dimension of the first $j+1$
two-row summands, by the permutation representation on
$j$-sets and Pieri's rule. Now \eqref{e:rows} proves
equality and the assertion for $j\ge M$.
\end{proof}

\subsection{Four boxes}

Without multiplicity-freeness one can have
two different three-piece answers for identical
one- and two-piece data.

Give the first diagram two disconnected boxes of
contents $0,2$, a translate of $(2,1)/(1)$, and the
second diagram one box of content $-1$. Give the
third diagram one box of content $0$ or $2$.
These are in the indicated tuple order. The adjusted
contents of the first diagram are $1/4,9/4$, of the
second $-1/2$, and of the last $3/4$ or $11/4$.
Thus in the first case the two attacks form a path
of length two with an isolated vertex. In the second
case they form two disjoint edges. Write $G_{ij}=G_0(\{i,j\})$
and $v=q-1$. All shifts vanish. For either tuple we get
\[
 G_{12}=G_{13}=e_1(e_1^2+v e_2),\qquad G_{23}=e_1^2 .
\]
Indeed the first two pairs have one edge and a free box,
and the last has no edge. What the pair polynomials forget
is whether the two attacks use the same box of the first
diagram.

An edge gives $e_1^2+v e_2$ and a path
on three vertices gives $e_1^3+2v e_1 e_2+v^2 e_3$,
by expanding each inversion weight as $1+v{\bf1}_{\rm inv}$.
For distinct colors all terms with fewer than two selected
edges cancel in \eqref{e:cum}, since they leave a color
isolated. The factor $v^2$ cancels the denominator. The two
cumulants are respectively
\[
                       e_1 e_3,\qquad e_2^2 .
\]
The second exceeds the first by $s_{22}$. Here the
product of the first piece with either singleton
has characteristic $s_1^3$, of multiplicity two at
$(2,1)$. The two-piece polynomials specify dimensions
of filtration steps, but the relative positions
of those steps matter.

A second four-box test uses four singleton diagrams with colors
$A,B,C,A$. Give the boxes contents $(0,0,0,2)$ or
$(3,2,1,0)$. The first graph is a triangle and an
isolated vertex. The second is a path on four vertices.
Their restrictions to any one or two \emph{colors}
agree in polynomial. The first three-color cumulant
minus the second is
\[
                         s_{31}+q s_{211}.
\]
Indeed the difference of whole polynomials is that
of $e_1$ times the triangle below and the four-vertex
path. The path is
$e_1^4+3v e_1^2e_2+v^2(2e_1e_3+e_2^2)+v^3e_4$
by expansion on edge subsets. Division of the difference
by $v^2$ gives the assertion by Pieri's rule. This
version loses information when combining pieces by
color. In the preceding version the first piece
itself was a single skew diagram.

\subsection{A cycle of changes}

Take three singleton pieces with distinct colors.
Every simple graph on these three labeled vertices
is attainable by allowing the corresponding order of
the pieces and translating the boxes. For example a
path occurs at positions $1/4,3/4,3/2$, and one can
match the three labels arbitrarily. The one-edge and
empty cases follow by moving vertices away, and the
triangle uses three boxes of equal content.
Consider the cube of the three edge insertions.
By grouping the three monomial types the triangle gives
\[
      e_1^3+(q^2+q-2)e_1e_2+(q-1)^2(q+1)e_3 .
\]
Subtract the three paths and add the three one-edge
terms, then subtract the empty term. The result is
\[
                 (q-1)^2\big(s_{21}+(q-1)s_{111}\big).
\]
Thus division by $(q-1)^3$ fails. In the mixed
difference of the cumulants all proper partition
terms cancel, leaving $s_{21}+(q-1)s_{111}$.
This explains the need for an independence condition
in Theorem~\ref{t:forest}.

%% file: collisions/tests.tex
\section{Verification and examples}\label{s:tests}

\subsection{Proof coverage}

The accompanying Lean development takes the spline route
of Section~\ref{s:bridge} for the LLT results. It constructs
the free images from the original diagrams and works over
the diagram variables until all required divisions and
matrix identities have been proved. It includes the
coefficient rule with repeated letters, the finite readout,
the alphabet bound for the numerical tests, reconstruction and
the two comparisons on matched tuples, the forest theorem,
the rectangular and row calculations, and the counterexamples.
For Corollary~\ref{c:placed} it starts with the separated
representations in a common module, extending the given
isomorphisms and constructing the whole cube.
The Schur expansions use Young fixed dimensions and alternating
determinants as in \cite{Splines}. The results are polynomial
identities in arbitrary finite alphabets, including the empty
alphabet. The equivalence with the power-sum definition of the
Frobenius characteristic is used in the text.

The independent geometric construction has different coverage.
The formal calculations include echelon coordinates, spectral
elimination, the cube argument for compatible cell data,
the matrix and grading tests in Section~\ref{s:pairs}, the
passage from these data to a positive expansion, and the
verification of the two systems of affine equations in
Sections~\ref{s:tableaux} and~\ref{s:orders}.
The geometric implication in Lean starts with explicit data
from cohomology. These include the cell exact sequences and
closed maps, the Thom squares, the grading, an action on the
separated space preserving the two-piece images, and the
comparison with partial flags. The proofs use the given cell
maps to construct triangular bases and to compare lifts.
The change of torus coordinates and the block product
description give the extra inputs used for the weighted
tests. In particular, the numerical reconstruction, comparisons
and forest argument for the weighted case can start with
one system of shuffle coordinates per tuple as in
Section~\ref{s:weighted}. The identifications between
different tuples and the commutation of the squares are then
derived. The existence of the geometric input data, including
the sheaf operations, the Springer action and the product
description, is proved here on paper. None is a premise of
the spline proof for diagrams. The explicit four-position
calculation in Section~\ref{s:orders} also has a direct
formal proof independent of cohomology.

\subsection{Finite computations}

Three programs use different parts of the argument.
They are independent of the proofs over $\C$.
\begin{itemize}
\item \texttt{collision\_slices.py} enumerates actual
matrices, including the square carrying two vertical
entries and examples with the disjunction of
Section~\ref{s:orders}. The computations over
$\mathbb F_2,\mathbb F_3,\mathbb F_5$ use respectively
$712$, $14\,625$, $23\,675$ matrices. At $5$ the two
largest spaces of dimension eight are omitted. They
check $1\,388\,880$ elementary conjugations and $39\,302$
splittings with explicit inverses. In $269$ comparisons
the alternating flag counts in the cube of fibers
are computed by the Jordan types of these matrices
and agree with the direct admissible-word answer
including its dimensional shift.
\item \texttt{collision\_filtrations.py} starts from the
pair weights of eleven tuples of rows of total size at
most eight. For the invariants of a Young subgroup,
a subset in the construction in Section~\ref{s:examples}
is recorded by counts $u_i$ of letters. The orbit sums
of the inclusion indicators of size $j$ take the values
$\prod_i\binom{u_i}{v_i}$ for $\sum_i v_i=j$.
Solving the pair congruences on these orbits over each
of the primes $101$ and $1009$ gives $776$ systems per
prime with at most $6480$ unknowns per system. After
removing the polynomial ring factor, the answers agree
with direct tableau enumeration.
\item \texttt{collision\_differences.py} checks both
four-box examples and the failure on a cycle in Section~\ref{s:examples}.
Using rows of lengths $(2,2,2)$, $(3,2,1)$,
$(1,1,1,1)$ and $(2,1,1,1)$ with bounded offsets
in all orders, it tests $1233$ comparable graph pairs.
For the colorings and changes in that sample there
are $4593$, $1575$ and $57$ realized forest comparisons
of sizes one, two and three, respectively. Both mixed
differences in Theorem~\ref{t:forest} are checked.
\end{itemize}

%% file: collisions/rectproof.tex
\appendix
\section{A coefficient calculation for rectangles}\label{s:rectproof}

We include the argument used for the rectangular input
of Corollary~\ref{c:rect}. The multiplicity-free property is
classical \cite[Theorem 3.1(iv)]{St}. For the product formula see \cite[Theorem 2.4]{O},
and for special cases including the square of a rectangular
Schur function see \cite[Lemma 3.3]{Sta}. The calculation below
works in any finite alphabet and also verifies the support
used in \eqref{e:rows}.

Write $\delta_m=(m-1,\ldots,0)$ and
$A_\alpha(X)=\det(X_j^{\alpha_i})_{1\le i,j\le m}$
in $m$ variables. Then $s_\lambda=A_{\lambda+\delta_m}/A_{\delta_m}$,
padding by zeros. For completeness, to separate the last
letter $z=X_m$, subtract
$z^{\lambda_i-\lambda_{i+1}+1}$ times row $i+1$ from row $i$
of the numerator, in increasing order of $i<m$. The new entry
in column $j$ is
\[
       (X_j-z)\sum_{h=\lambda_{i+1}}^{\lambda_i}
                       z^{\lambda_i-h}X_j^{h+m-1-i}.
\]
The last column now has only the bottom entry $z^{\lambda_m}$.
Expand there, cancel the same linear factors in the denominator
and use multilinearity in the rows. This gives the branching
formula
\[
 s_\lambda(X_1,\ldots,X_{m-1},z)=
 \sum_{\lambda_i\ge u_i\ge\lambda_{i+1}}
             z^{|\lambda|-|u|}s_u(X_1,\ldots,X_{m-1}) .
\]
The inequalities say that $\lambda/u$ has at most one box
in each column. Starting from the empty shape these steps
record exactly semistandard tableaux, by entering the current
letter on each new strip. Conversely the entries at most a
given letter give the successive shapes. In particular the
rectangular single-piece functions obtained from the original
box coordinates are the indicated Schur polynomials.

\begin{prop}\label{p:rectrule}
Let $a\ge c>0$ and $b,d>0$. In $m=b+r$ variables the coefficient
of $s_\lambda$ in $s_{(a^b)}s_{(c^d)}$ is one if there exists
$u\subseteq(c^d)$ with
\[
  \ell(u)\le b,\qquad
  \ell(u^\vee)\le r,\qquad
  \lambda=(a+u_1,\ldots,a+u_b,u^\vee_1,\ldots,u^\vee_r),
  \qquad u^\vee_i=c-u_{d+1-i}\ (1\le i\le d),
\]
and zero otherwise. Pad both $u$ and $u^\vee$ by zeros.
For $m<b$ the product vanishes.
\end{prop}

\begin{proof}
Split the variables into $X$ of length $b$ and $Y$ of length
$r$. Cutting a tableau of shape $(c^d)$ after the first
alphabet gives
\[
        s_{(c^d)}(X,Y)=
          \sum_{u\subseteq(c^d)}s_u(X)\,s_{u^\vee}(Y).
\]
Indeed rotate the complement by a half turn and reverse
the order of the second alphabet. This recovers a straight
tableau, and symmetry removes the variable reversal. Each
variable in this rectangular factor has exponent at most $c$,
by column strictness.

Extract the coefficient of $(X,Y)^{\lambda+\delta_m}$
from $A_{(a^b)+\delta_m}(X,Y)s_{(c^d)}(X,Y)$. This extracts
the Schur coefficient since the requested exponent vector
is strictly decreasing. The first $b$ exponents in the
alternant are at least $a+r$, the remaining ones at most
$r-1$. If a determinant term uses a large exponent on a
$Y$-variable it must use a small one on an $X$-variable.
Even after multiplication, the latter exponent is then
at most $r-1+c<a+r$, impossible in the requested monomial.
Thus we can replace the alternant by
\[
         (X_1\cdots X_b)^{a+r}
                  A_{\delta_b}(X)A_{\delta_r}(Y).
\]
Using the cut formula, each surviving summand gives two
alternants. Strict decrease in each block forces the two
identity permutations, with coefficient one and exactly
the stated exponents. The first $b$ parts determine $u$,
so at most one summand contributes. For too few letters a
full column of the first rectangle cannot be filled.
\end{proof}

%% file: collisions/end.tex
\end{document}